\def\AuthorLine{Yi Ni}
\def\AffiliationLine{Carnegie Mellon University}
\def\ContactLine{\href{mailto:yini@andrew.cmu.edu}{\texttt{yini@andrew.cmu.edu}}%
  \quad\textperiodcentered\quad
  \href{https://orcid.org/0009-0005-1664-6011}{ORCID 0009-0005-1664-6011}}
\newcommand{\ManuscriptDate}{3 January 2027}

\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[width=157mm,top=25mm,bottom=26mm,headheight=22.5pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{newtxtext}
\usepackage{mathtools,amsthm}
\usepackage{newtxmath}
\usepackage[final]{microtype}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,positioning}
\usepackage{caption,fancyhdr,titlesec,xurl}
\definecolor{Ink}{HTML}{152E43}
\definecolor{Accent}{HTML}{08665F}
\definecolor{Warm}{HTML}{A44721}
\definecolor{Light}{HTML}{E7F2F1}
\definecolor{Rule}{HTML}{9CAFB2}
\usepackage[colorlinks=true,linkcolor=Accent,urlcolor=Accent,citecolor=Accent,
  pdftitle={Four-terminal extensions for random-cluster connectivity below one},
  pdfsubject={Connectivity correlations in the finite random-cluster model},
  pdfkeywords={random-cluster model, connectivity, graph gluing, boundary partitions},
  pdfauthor={\AuthorLine},pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Rule}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\Large\bfseries\color{Ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{Ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .5ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .4ex minus .2ex}{.9ex}
\setlist{leftmargin=*,nosep,topsep=.45em,itemsep=.35em}
\newtheoremstyle{result}{.7em}{.7em}{\itshape}{}{\bfseries\color{Ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Exp}{\mathbb E}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\TT}{\mathcal T}

\newcommand{\F}{\mathcal F}
\newcommand{\Dih}{\mathcal D}
\newcommand{\Rpos}{\mathbb R_{\ge 0}}
\newcommand{\Npos}{\mathbb Z_{\ge 0}}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\mpar}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\probname}{\c{C}i\c{c}eksiz and Ravichandran}
\newcommand{\pkg}{\code{anc/}}

\tikzset{edge/.style={line width=.82pt,draw=Ink},
  arm/.style={line width=.78pt,draw=Accent},
  site/.style={circle,inner sep=0pt,minimum size=5pt,fill=Ink},
  markedsite/.style={circle,fill=white,draw=Ink,line width=.85pt,inner sep=.6pt,minimum size=16pt},
  dotlabel/.style={font=\small\color{Ink},inner sep=1.6pt}}
\title{Four-terminal extensions for random-cluster connectivity below one}
\author{\AuthorLine}
\date{\ManuscriptDate}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{Ink}Four-terminal extensions for random-cluster\\[2pt]
connectivity below one\par}
\vspace{7pt}{\large\bfseries\AuthorLine\par}
\vspace{2pt}{\normalsize\AffiliationLine\par}
\vspace{1pt}{\small\ContactLine\par}
\vspace{5pt}{\small\ManuscriptDate\par}
\end{center}
\begingroup\small
\noindent\textbf{Abstract.}
Consider two disjoint pairs of vertices in a finite random-cluster
model with \(0<q<1\) and positive edge activities. Suppose their
connection indicators have nonnegative covariance. We show that
this inequality persists when up to four new vertices are joined
arbitrarily to one another and to the four terminals. For three
new vertices, the covariance numerator has nonnegative coefficients
in all new edge activities, including those of additional edges
between terminals. For four new vertices we obtain the same conclusion
for the edges between them, with the activities of the edges to the
terminals held fixed. The proof groups three adjacent coefficients for
a single orbit of paths.

We also determine the 55 extreme rays of a cone defined by known
three-terminal inequalities. For four networks sharing a centre,
we prove that the associated multilinear form is nonnegative on
the product of four copies of this cone. This extends Peng's
graph inequality to arrays outside the closed conic hull of
network products. The supplementary material includes integer
certificates and two separate verification scripts.
\par\endgroup

\section{The extension problem}\label{sec:intro}
Attaching a network to a graph changes both the connections among
the original vertices and the relative weights of the original
configurations. Which attachments preserve nonnegative covariance
between two connection indicators?

Let \(G=(V,E)\) be a finite undirected graph. For \(0<q<1\) and activities
\(z_e>0\), give \(A\subseteq E\) weight
\[
 w_G(A)=q^{k_G(A)}\prod_{e\in A}z_e ,
 \qquad Z_G(B)=\sum_{A\in B}w_G(A),\qquad Z_G=Z_G(2^E),
\]
where \(k_G(A)\) counts the components of \((V,A)\), isolates included.
For distinct marks \(\TT=\{a,b,c,d\}\), let \(X=\{a\conn b\}\) and
\(Y=\{c\conn d\}\). Write
\begin{equation}\label{eq:delta}
 \Delta_G=Z_G(X\cap Y)Z_G-Z_G(X)Z_G(Y)
          =Z_G^2\Cov_G(\ind_X,\ind_Y).
\end{equation}
Conjecture~6.3 of \probname~\cite{CR} asks whether \(\Delta_G\ge0\)
for every such graph.

Fix a base graph \(H\) with these four marks. For the given pairing,
\(q\) and edge activities of \(H\), we assume that
\begin{equation}\label{eq:base}
                       \Delta_H\ge0 .
\end{equation}
An attachment has its own edges and meets \(H\) only at the marks.
Parallel edges carry distinct labels.

\begin{mainthm}[Small attachments]\label{thm:small}
Adjoin \(k\) vertices to \(H\), with any set of \emph{internal edges}
between new vertices and any set of \emph{arms} joining new vertices to
marks. Suppose \eqref{eq:base} holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{part:three} For \(k=3\), even allowing additional edges between
marks, every coefficient of \(\Delta_G\) in all the new activities is nonnegative.
\item\label{part:four} For \(k=4\), fix the arm activities at arbitrary
nonnegative values. Every coefficient of \(\Delta_G\) in the internal
activities is nonnegative.
\end{enumerate}
In both cases \(\Delta_G\ge0\) for all positive new activities.
\end{mainthm}

Throughout, \(q\) is fixed. Part~\ref{part:three} also covers fewer
than three new vertices, since adjoining an isolate multiplies
\(\Delta_G\) by \(q^2\). For a simple attachment in
part~\ref{part:four}, fixing up to sixteen arm activities leaves
at most six internal variables. We may iterate the theorem by
fixing the new activities after each step and taking the resulting
graph as the next base.

\mpar{An example beyond the size bounds}
Starting from four isolated marks, apply part~\ref{part:four} twice,
each time adjoining a copy of \(K_4\) and joining each of its
vertices to all four marks. The resulting graph has 12 vertices
and 44 edges, exceeding both bounds in \cite[Theorem~D]{NiuI}.
It remains connected after the deletion of any three vertices,
since at least one mark and at least one vertex of each clique
survive, and every surviving mark is adjacent to every surviving
interior vertex. The same construction works for arbitrarily many
copies of \(K_4\).

\subsection{A comparison on a cone of boundary data}\label{sec:formalintro}
The four networks in Figure~\ref{fig:hub} share a new centre \(o\)
and have disjoint interiors of arbitrary size. Each network has
three terminals, namely \(o\) and one of the pairs \(ac,cb,bd,da\).
An unused terminal may be included as an isolate.
Peng's three-interface theorem and four-arm extension imply sign
preservation for this construction \cite{PengTriangles,PengStar}.
We consider the resulting inequality on a larger set of boundary data.

Write \(\lambda\) for the masses of the five partitions of the three
terminals of a network. In the expansion of \(2\Delta_G\), each
network contributes the symmetric array
\((\lambda_i\lambda_j)_{0\le i,j\le4}\). Replacing these four
arrays by arbitrary symmetric matrices \(v^g\) gives, up to a
positive scalar, the multilinear form \(\F_4\) of \eqref{eq:multi}.
On each nonnegative array the six comparisons of
Niu~\cite[\S3.3]{NiuII}, written as \eqref{eq:cone}, define a
cone \(\mathcal C_q\). The inequalities of
Section~\ref{sec:baseclass} define a set \(\mathcal H_q\)
of admissible vectors \(h\) of fifteen base partition weights.

\begin{mainthm}[Boundary comparison]\label{thm:hub}
For every \(0<q<1\), the 55 vectors of Table~\ref{tab:generators}
generate \(\mathcal C_q\), one on each extreme ray.
For \(h\in\mathcal H_q\),
\[
      \F_4(v^1,v^2,v^3,v^4)\ge0
         \qquad\text{for all }v^1,v^2,v^3,v^4\in\mathcal C_q .
\]
In particular the base may be any graph satisfying \eqref{eq:base}.
\end{mainthm}

To see that the enlargement is strict, consider the symmetric
array \(e_{01}\) with ones at \(01,10\) and zeros elsewhere.
It belongs to \(\mathcal C_q\), yet its quadratic form takes the
value \(-2\) at \((1,-1,0,0,0)\). Every matrix in the closed
conic hull of the products \(\lambda\lambda^{\mathsf T}\) is
positive semidefinite. Section~\ref{sec:hub} shows how to detect
the difference by varying the graph \(H\).

For example, on each side of Figure~\ref{fig:hub} take a private
clique of order \(m\) and join every vertex of that clique to \(o\)
and the two indicated marks. Removing the marks leaves a single
component of order \(4m+1\). In the preceding example with copies
of \(K_4\), each clique touches all four marks even after one
of its vertices is deleted, so it fails the common-centre condition.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.96cm,y=.96cm,baseline=(current bounding box.center)]
\coordinate (a) at (-2.68,0);
\coordinate (c) at (0,1.72);
\coordinate (b) at (2.68,0);
\coordinate (d) at (0,-1.72);
\coordinate (o) at (0,0);
\foreach \i/\j/\x/\y in {a/c/-1.39/.91,c/b/1.39/.91,b/d/1.39/-.91,d/a/-1.39/-.91}{
 \coordinate (m) at (\x,\y);
 \draw[arm] (\i)--(m)--(\j) (m)--(o);
 \node[draw=Accent,rounded corners=4pt,fill=Light,inner xsep=7pt,inner ysep=4pt]
 at (m) {\(\mathcal N_{\i\j}\)};
}
\foreach \v in {a,b,c,d}{\node[markedsite] at (\v) {\(\v\)};}
\node[markedsite,draw=Accent,fill=Accent,text=white] at (o) {\(o\)};
\end{tikzpicture}
\hspace{1.4cm}
\begin{tikzpicture}[x=.96cm,y=.96cm,baseline=(current bounding box.center)]
\foreach \s in {-1,1}{
 \foreach \t in {-1,1}{
  \coordinate (u) at (\s*1.05,\t*1.29);
  \coordinate (v) at (\s*1.35,\t*.32);
  \coordinate (w) at (\s*2.18,\t*1.06);
  \draw[arm] (u)--(0,0)--(v) (0,0)--(w);
  \draw[edge] (u)--(v)--(w)--cycle;
  \foreach \r in {u,v,w}{\node[site] at (\r) {};}
 }}
\node[markedsite,draw=Accent,fill=Accent,text=white] at (0,0) {\(o\)};
\end{tikzpicture}
\caption{Each box on the left represents a network on the three
boundary vertices indicated by its incident lines. On the right,
removing the four marks leaves four triangles joined to the
common centre (\(m=3\)).}
\label{fig:hub}
\end{figure}

\mpar{Proof strategy}
The determinant in \eqref{eq:delta} couples two copies of the
base, each described by the weights of the fifteen partitions
of the marks. For Theorem~\ref{thm:small} we colour the new
edges according to the copies in which they occur. For
Theorem~\ref{thm:hub} we retain the five boundary states of
each network in both copies and reduce to the extreme rays
of \(\mathcal C_q\). Both arguments lead to quadratic forms in the
base weights, which we study in Sections~\ref{sec:algebra}
and~\ref{sec:cert}. Sections~\ref{sec:cone} and~\ref{sec:hub}
prove Theorem~\ref{thm:hub}, and Section~\ref{sec:small} proves
Theorem~\ref{thm:small}.

\subsection{Relation to previous work}\label{sec:previous}
\mpar{Attachments}
Liu~\cite[split-root report, \S4]{Liu} and Lan~\cite[Theorem~3.2]{LanII}
prove that attaching an arbitrary network along at most three
\emph{marks} preserves nonnegative covariance. See also the
formal reduction of \texttt{0thomas}~\cite{Thomas} and Peng's
stronger margins and component reductions~\cite{PengMargins,PengShort}.

Liu~\cite[four-arm report, Theorem~2]{Liu} and
Lan~\cite[Theorem~3.5]{LanII} treat multiple stars.
Lan's Corollary~3.6 also covers trees with disjoint interiors and
distinct marked leaves. For an arbitrary base satisfying
\eqref{eq:base}, Peng treats a four-arm star and two adjacent new
vertices \cite{PengStar,PengDouble}. In the latter case he verifies
the mixed coefficient of the joining edge at each multidegree in
the arm activities. Lemma~\ref{lem:aux} gives self-contained
certificates for the four comparisons we use from these cases.

In Note~14, Peng~\cite[Theorem~A]{PengNotes} proves a stronger
pointwise bound when every component off the marks is a star or a
triangle, a class that includes all hosts whose components off the
marks have order at most three. Theorem~B of that note allows an
exterior satisfying a directional covariance bound and a
three-terminal condition after wiring. For three new vertices,
Theorem~\ref{thm:small} requires only \eqref{eq:base} on the
exterior and gives the sign of every coefficient in the new
activities.

\mpar{Common centres}
For graph inputs Theorem~\ref{thm:hub} recovers a consequence
of Peng's three-interface theorem and four-arm extension
\cite{PengTriangles,PengStar}. To see this, adjoin \(o\) to
\(H\) as an isolate and specify the four triples \(aco,cbo,bdo,dao\).
By Theorem~C in \cite[\S5 of the note on three interfaces]{PengTriangles},
it suffices to consider, on each triple, the two possible edges
from \(o\) to the marks. Combining parallel edges yields a single
star with at most four arms, to which Peng's \code{four\_star}
theorem~\cite{PengStar} applies under \eqref{eq:base}.
The case of four isolated marks appears explicitly in
\cite{PengTriangles}. Peng's mixtures of network laws depend on the
exterior. The generators in Theorem~\ref{thm:hub} depend only on \(q\)
and give a comparison on the entire product of cones.

\mpar{Size bounds and other decompositions}
We measure the size of the host \(G\) in \eqref{eq:delta}, where
\(ab\) and \(cd\) specify connection events, and use the term
\emph{augmented graph} for \(G\) with two additional labelled
test edges.
Liu~\cite[three-neighbour report, Theorem~A]{Liu} and
Lan~\cite[Theorem~5.1]{LanI} give a stronger bound when the
four marks together have at most three distinct neighbours outside
the marks, a condition met by every host of order at most seven.
Lan~\cite[Theorem~5.6]{LanI} treats order eight for \(2/3\le q<1\).
In Peng's seven-vertex calculation \cite{PengSeven},
\code{up\_to\_three} counts all active interior vertices remaining
after pruning, and \code{four\_thin} imposes an additional
restriction at a mark. Theorem~\ref{thm:small} counts only the
vertices being attached.

Niu~\cite[Theorems~C and~D]{NiuI} reports a chain result with
pieces of order at most nine and the covariance inequality
for hosts with at most ten vertices or at most nineteen edges.
For hosts of order at most nine, the calculation in \cite[\S7]{NiuI}
also covers the coefficient in which every edge occurs once.
Qian~\cite{Qian} gives coefficientwise bounds when each block
has rank at most seven, nullity at most five, or at most fourteen
edges. For trees of pairs and small blocks see Altes and
Altes~\cite{Altes,AltesB}. Peng~\cite{PengSP} considers coefficients
jointly in \(q\) and the activities on series-parallel multigraphs.
Our results hold at fixed \(q\) for arbitrary base graphs satisfying
\eqref{eq:base}.

\mpar{Four-terminal comparisons}
Niu~\cite[Theorems~A and~B]{NiuII} connects two networks to four
new query vertices by eight gate edges. The full coefficient
theorem assumes terminal cliques or a substitute condition on the
two tables. Under just the two interior sign conditions, Niu
treats 207 of the 351 orbits with no isolated query vertex.
Directly identifying corresponding terminals amounts to taking
exponent two at all eight gates. Appendix~\ref{app:gates} shows
why this word lies outside the 207 orbits. Our proofs exploit
the structure of one network through its edge expansion or
its three-terminal inequalities.

\mpar{Forests}
Holding \(z_e/q\) fixed as \(q\) tends to zero gives the weighted
forest model. In this setting Schubr~\cite[Theorem~1.1]{SchubrOne}
proved nonnegativity of all edge coefficients when each component
off the marks has order at most three, and Titov~\cite[\S\S1 and 5]{Titov}
extended this to order four. For a mixed class of components see
Schubr's fifth edition~\cite[Theorems~1.5--1.6]{SchubrFive}.
Niu~\cite[Theorem~E]{NiuI} gives a strengthened pointwise bound
for forests with up to six vertices per component off the marks.
A separating vertex between two terminal networks also occurs
in Titov's work on \emph{edge} covariance for forests
\cite{TitovSep}, with different events and terminal placements.

\section{Boundary tables and comparison forms}\label{sec:algebra}
\subsection{One copy and two copies}
Let \(D=(d,u,v,w)\) give the masses of the four outcomes \(00,10,01,11\)
of \(X,Y\), in that order. Write
\[
 Q(D)=dw-uv,\qquad
 \Phi(D,E)=d_Dw_E+w_Dd_E-u_Dv_E-v_Du_E .
\]
In particular, \(Q(D_G)=\Delta_G\) for the table of \(G\), and
\(Q(D+tE)=Q(D)+t\Phi(D,E)+t^2Q(E)\). If \(D,E\) are
the deletion and contraction tables of an edge of ordinary activity
\(t\), their sum \(D+tE\) is the actual table. An open edge and its
contraction have the same component count.

Let \(Z_D\) denote the sum of the entries of \(D\). When \(Z_D>0\),
let \(x_D,y_D\) be the two marginal probabilities and
\(c_D=Q(D)/Z_D^2\). Direct expansion gives
\begin{equation}\label{eq:polar}
 \frac{\Phi(D,E)}{Z_D Z_E}
   = c_D+c_E+(x_D-x_E)(y_D-y_E).
\end{equation}
Thus even knowledge of the signs of the two determinants need not
control the mixed term.

For a partition \(i\) of a set of \(m\) vertices, let \(\#i\) be
the number of blocks and \(r(i)=m-\#i\). Let \(i\vee j\) denote the
equivalence relation generated by the two partitions. We use
\[
 \eta(i,j)=r(i)+r(j)-r(i\vee j).
\]
If two graphs, initially disjoint, are glued at these \(m\) vertices,
a pair of configurations inducing \(i,j\) loses
\(\#i+\#j-\#(i\vee j)=m-\eta(i,j)\) components.
This is the boundary-partition counting rule underlying splitting
formulae for graph polynomials, as in \cite[\S2]{Burgos}.
It also applies when internal components miss the boundary.

Number the partitions of \(\TT\) as follows, with a dot separating
blocks. In formulas an index can stand for its partition.
\begin{center}
\setlength{\tabcolsep}{5.6pt}
\begin{tabular}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
\toprule
\(0\quad a.b.c.d\)&\(1\quad ab.c.d\)&\(2\quad a.b.cd\)&\(3\quad ac.b.d\)&\(4\quad ad.b.c\)\\
\(5\quad bc.a.d\)&\(6\quad bd.a.c\)&\(7\quad ab.cd\)&\(8\quad ac.bd\)&\(9\quad ad.bc\)\\
\(10\quad abc.d\)&\(11\quad abd.c\)&\(12\quad acd.b\)&\(13\quad bcd.a\)&\(14\quad abcd\)\\
\bottomrule
\end{tabular}
\end{center}

Let \(h_i\) be the sum of the weights of configurations of \(H\)
giving partition \(i\). All \(h_i\ge0\) and \(h_0>0\) by the empty
configuration. Denote by \(e(p)\) the unit vector of the cell read
from partition \(p\). Define
\begin{equation}\label{eq:M}
  M_\pi=\sum_{i=0}^{14} h_i q^{\eta(i,\pi)}e(i\vee\pi).
\end{equation}
Identifying the vertices of \(H\) within each block of \(\pi\)
reduces the component count by \(r(i\vee\pi)-r(i)\).
Consequently \(M_\pi=q^{r(\pi)}D_{H/\pi}\). Write
\(\Phi(i,j)=\Phi(M_i,M_j)\), so that \(Q(M_0)=\Delta_H\).

Let an attachment \(K\) have the four marks and \(k\) further vertices.
Use \emph{reduced} activities \(x_e=z_e/q\) for its edges. For
\(S\subseteq E(K)\), let \(\pi_S\) be its partition on the marks,
\(\nu(S)=|S|-(4+k)+k_K(S)\) its nullity, and \(x^S=\prod_{e\in S}x_e\).
By the counting rule,
\begin{equation}\label{eq:transfer}
 D_{H\cup K}=q^k T_K,\qquad
 T_K=\sum_{S\subseteq E(K)}q^{\nu(S)}x^S M_{\pi_S}.
\end{equation}
Indeed, before gluing, the new weight is \(q^{4+k+\nu(S)}x^S\).
The factor \(q^{-4}\) and the correction in \eqref{eq:M} account for
the identifications. Related four-terminal gluing identities and
limitations of abstract table tests are given in \cite{PengBarrier}.
We will take coefficients of \(Q(T_K)\). Multiplication by \(q^{2k}\) and positive rescaling of each variable
preserve their signs. The use of the fifteen weights, polarizations
and reduced activities follows Liu~\cite[extremal report, \S\S4--7]{Liu}
and Peng~\cite{PengStar,PengDouble}.

\subsection{Comparisons at a common endpoint}\label{sec:incident}
We now allow the two tests to share an endpoint. Let \(J\) be
the event that both tests would join the same two distinct
components. For disjoint pairs \(ab,cd\), this is the union
of states 8 and 9, while for \(ab,ac\) it is the state \(bc.a\)
on the three vertices. Put
\[
 \ell=1-q,\quad p=\Prb(X),\quad y=\Prb(Y),\quad
 j=\Prb(J),\quad c=\Cov(\ind_X,\ind_Y).
\]
Wiring \(X\) means identifying its two vertices. Up to a common
factor the change of weight is \(1-\ell\ind_X\), and the new
second indicator is \(\ind_Y+\ind_J\). Thus
\begin{equation}\label{eq:wire}
 \Prb_{/X}(Y)-y=\frac{j-\ell c}{1-\ell p}.
\end{equation}

The known inputs for two tests with a common endpoint are
\begin{equation}\label{eq:bounds}
             c\ge pj,\qquad c\ge yj,\qquad j\ge\ell c.
\end{equation}
These are Liu's Corollary~3 in the split-root report
\cite[\S2, (5)--(7)]{Liu} and Lan's Corollary~1.5
\cite{LanI}. We recall the argument to make clear why the bounds
apply after the identifications used in our certificates.

First, increasing an activity incident to \(a\) cannot decrease
\(\Prb(a\conn b)\). This is the incident comparison
\cite[(1.19)]{LanI}. For a derivation from the site expansion
\cite[\S4.2, Theorem~4.3]{BBC}, remove \(a\) and use independent
edge probabilities \(z_e/(1+z_e)\) on the remaining graph. Denote
the expectation by \(\Exp_0\). Let \(\xi_i=\prod_{e=ai}(1+z_e)^{-1}\)
and \(\xi_C=\prod_{i\in C}\xi_i\). Summing over the edges to \(a\)
gives
\[
 L(\xi)=\Exp_0\prod_C(1-\ell\xi_C),\qquad
 \Prb(a\not\conn b)=-\frac q\ell\,\xi_b\partial_b\log L(\xi),
\]
where \(C\) ranges over open components after deleting \(a\).
Indeed the component containing \(b\) contributes \(q\xi_C\)
when required to miss the root. The multivariate theorem of
Bencs, Borb\'enyi and Csikv\'ari gives nonnegative Taylor
coefficients of \(-\log L\) and zero-freeness of \(L\) on the
closed unit polydisc. See also the positive site pressure and
adjacent-edge comparison in \cite{Pressure}. Differentiation in
the interior and continuity at the boundary show that lowering a
\(\xi_i\) cannot increase the disconnection probability. Loops
factor out. Parallel edges can be combined by multiplying their \(1+z_e\)
factors. Sending the activity of a new edge to infinity realizes
the corresponding identification.

In particular, if \(X=ab,Y=ac\), wiring \(X\) cannot lower the
probability of \(Y\), proving the last inequality of
\eqref{eq:bounds}. For the first one, when \(p>0\),
subtracting \eqref{eq:wire} from
\(\Prb(Y\mid X)-y=c/p\) gives
\begin{equation}\label{eq:conditional}
       \Prb(Y\mid X)-\Prb_{/X}(Y)
       =\frac{c-pj}{p(1-\ell p)}.
\end{equation}
We show by induction on the number of edges that the left-hand
side is nonnegative. The assertion is immediate if a test is
constant or the tests coincide. If \(p=0\), the bound \(c\ge pj\)
holds directly, covering in particular an isolated root.

Expose a nonloop edge at \(a\), labelling the closed and open
branches by \(0\) and \(1\). Write \(\lambda_i\) for the
probability of branch \(i\), \(p_i\) for the probability of \(X\)
in that branch, and \(y_i^*\) for the probability of \(Y\) after
wiring \(X\) within it. The incident comparison before and after
wiring gives \(p_1\ge p_0\) and \(y_1^*\ge y_0^*\), with equality
in the latter comparison if the exposed edge becomes a loop.

Conditioning on \(X\) gives branch weights proportional to
\(\lambda_i p_i\), whereas wiring \(X\) gives weights proportional
to \(\lambda_i(1-\ell p_i)\). Since \(t/(1-\ell t)\) is increasing,
the conditional mixture puts at least as much weight on branch~1.
In each branch with \(p_i>0\), the induction hypothesis bounds the
conditional probability of \(Y\) below by \(y_i^*\). Branches
with \(p_i=0\) have zero conditional weight. Comparing the two
mixtures now gives \(\Prb(Y\mid X)\ge\Prb_{/X}(Y)\), proving
\(c\ge pj\) by \eqref{eq:conditional}. Exchanging the tests gives
\(c\ge yj\).

For the certificates we use \(H\) itself and its six single-pair
wirings. In each case choose three distinct terminal classes in
order and test the first against the other two. With \(Z'\) the
sum of the corresponding scaled table \eqref{eq:M}, the three
quadratic forms are
\begin{equation}\label{eq:rows}
 H'= (Z')^2(j-\ell c),\qquad
 X'= (Z')^2(c-pj),\qquad
 Y'= (Z')^2(c-yj).
\end{equation}
By \eqref{eq:bounds} all three are nonnegative for graph inputs,
including those for which some \(h_i\) vanish.

\subsection{Mixed forms}\label{sec:mixed}
Let \(\Dih\) be the group of eight permutations preserving the
unordered pair of pairs \(\{ab,cd\}\). Its action relabels the
base weights \(h_i\) and may interchange \(X\) and \(Y\), thereby
preserving \eqref{eq:base}. We use the following forms and all
their \(\Dih\)-images, following the real-edge and mixed-link
calculations of Liu~\cite[extremal report, \S5]{Liu} and
Peng~\cite{PengStar,PengDouble}. The first column gives the
names used in the certificates.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Name & Form\\
\midrule
\code{base} & \(Q(M_0)\)\\
\code{same} & \(\Phi(3,3)\)\\
\code{cross} & \(\Phi(0,3)\)\\
\code{triple} & \(\Phi(0,12)\)\\
\code{test} & \(\Phi(0,1)\)\\
\code{two\_cross} & \(\Phi(3,4)\)\\
\code{pair\_mix} & \(\Phi(0,10)+\Phi(1,3)\)\\
\code{three\_mix} & \(\Phi(0,14)+\Phi(1,12)+\Phi(3,11)+\Phi(10,4)\)\\
\bottomrule
\end{tabular}
\end{center}

Wiring \(ac\) leaves two tests with a common endpoint and raises
both marginals weakly. This proves the \code{same} and
\code{cross} comparisons by \eqref{eq:polar} and
\eqref{eq:bounds}. Wiring \(acd\) makes \(Y\) certain and
can only increase the probability of \(X\), by wiring first
\(ac\) and then \(ad\). This proves \code{triple}.

Adding an actual edge with the endpoints of \(X\), with reduced
activity \(x\), gives the identity
\begin{equation}\label{eq:test}
 Q_{\rm new}=(1+qx)Q_{\rm old}+x(d+v)Z(J).
\end{equation}
Indeed the \(00,01\) entries stay fixed. The increments in the
\(10,11\) entries are \(x(d-Z(J)+qu)\) and \(x(v+Z(J)+qw)\).
See also \cite[\S3.2]{NiuII} for the disjoint-pair formula.
This proves \code{test}. It also shows that any coefficient
nonnegativity already proved in other new variables survives
the addition of this edge, since \(d,v,Z(J)\) are sums of
configuration weights.

For \code{two\_cross}, let \(x_i,y_i,c_i\) refer to \(M_i\)
for \(i=3,4\). Wiring \(Y\) in either quotient yields the same
probability \(x_*\) of \(X\), namely that in \(H/acd\).
The incident comparison and \eqref{eq:conditional} give
\[
                   x_*\ge x_i,\qquad c_i\ge y_i(x_*-x_i).
\]
If \(x_i\le x_j\) and \(y_i\ge y_j\), then
\(c_i\ge (y_i-y_j)(x_j-x_i)\). This covers either ordering
of opposing marginal changes. In the other cases the last term
of \eqref{eq:polar} is already nonnegative.

Finally add \(ac,ad\) with reduced activities \(x,y\).
The table is
\[
                    M_0+xM_3+yM_4+xyM_{12}.
\]
The \(xy\) coefficient of the determinant is the sum of
\code{triple} and \code{two\_cross}. The \(x^2y,xy^2\) coefficients
are nonnegative by \(x_*\ge x_i\) and \eqref{eq:polar}, since
\(Y\) is certain in \(M_{12}\). The \(x^2y^2\) coefficient vanishes,
and the preceding comparisons cover the remaining terms.
Adding \(ab\) by \eqref{eq:test} and taking each activity once gives
\code{three\_mix}, or \code{pair\_mix} if \(ad\) is omitted.

\subsection{Base inputs for the algebraic comparison}\label{sec:baseclass}
Let \(\mathcal H_q\) consist of all \(h\in\Rpos^{15}\) with \(h_0>0\)
satisfying the following requirements.
\begin{itemize}
\item All three forms in \eqref{eq:rows} are nonnegative for each
allowed wiring and ordered choice of three distinct classes.
\item The eight forms listed in Section~\ref{sec:mixed} and all
their \(\Dih\)-images are nonnegative.
\end{itemize}
For formal \(h\) these are polynomial inequalities obtained from
\eqref{eq:M} by reading the events on the joined partitions.
The condition \(h_0>0\) ensures that each \(Z'\) is positive.
The preceding comparisons show that every graph satisfying
\eqref{eq:base} gives an element of \(\mathcal H_q\).

\section{Polynomial certificates}\label{sec:cert}
\subsection{Complementary colourings}
In two copies, the exponent of a new edge is \(0,1\) or \(2\).
If a nonempty set \(L\) of edges each occurs once, and no other
edge occurs, the copies use complementary subsets of \(L\).
Write \(F_L=[\prod_{e\in L}x_e]Q(T_K)\), with every activity
outside \(L\) set to zero. Fix \(e_*\in L\). From \eqref{eq:transfer},
\begin{equation}\label{eq:colour}
 F_L=\sum_{\substack{R\subseteq L\\e_*\in R}}
 q^{\nu(R)+\nu(L\setminus R)}\,\Phi(\pi_R,\pi_{L\setminus R}).
\end{equation}
One can regard \(R\) as red and its complement as blue. The
other choice of the colour of \(e_*\) is included in the
polarization. For \(L=\varnothing\) take \(Q(M_0)\).
This complementary-colour calculation has precedents in
\cite[\S7]{NiuI}, \cite[\S2]{Titov}, \cite{PengSeven} and
\cite{Qian}. We keep
the base uncoloured and use both copies of its full partition law.

Both \eqref{eq:colour} and the targets for a common centre will be
polynomials \(F(q,h)\) with integer coefficients, quadratic in
\(h=(h_0,\ldots,h_{14})\). A typical target has signed coefficients.
We use polynomial multiples of already valid comparisons on
the \emph{same} \(h\). This follows the certificate method of
Peng~\cite{PengStar,PengDouble}.

\subsection{The certificate identity}\label{sec:identity}
For each nonzero polynomial \(f(q,h)\) separately, put \(d_f=\deg_q f\)
and define
\[
            \widehat f(s,h)=(1+s)^{d_f} f\bigl(s/(1+s),h\bigr).
\]
Take \(d_0=0\). For \(s>0\), this preserves the sign at
\(q=s/(1+s)\), and \(q^i\) contributes \(s^i(1+s)^{d_f-i}\).
Let \(L_i\) range over previously established comparison forms.
A certificate gives nonnegative integer polynomials \(P,R_i\)
such that
\begin{equation}\label{eq:identity}
 P\,\widehat F-\sum_i R_i\,\widehat L_i
      \ \in\ \Npos[s,h_0,\ldots,h_{14}].
\end{equation}
At least one term of \(P\) is \(c s^j h_0^r\) with \(c>0\).
It follows that \(P>0\) for every admissible base, even on
the boundary where some of the other \(h_i\) vanish. Therefore
\eqref{eq:identity} proves \(F(q,h)\ge0\) throughout the required
domain.

The files give \(P\) and the \(R_i\) by listing their monomials.
A monomial uses at most two factors \(h_i\), with repetition allowed.
In some records a sum of images of the displayed terms under
symmetries fixing \(F\) is taken. The verifiers check the symmetry
on the target itself and apply it to the factors as well as the row.
One may divide a target by a common positive integer factor
or a common power of \(q\) before applying \eqref{eq:identity}.
When the target is a sum, this is done only after addition.

\mpar{A worked record}
Take \(L=\{ad,bc\}\). The direct target is
\(F=\Phi(0,9)+\Phi(4,5)\).
Use \(Y'_{4;abc}\) to mean the last form in \eqref{eq:rows}
with wiring 4 and tests \(ab,ac\), and \(X'_{5;abd}\) the middle
form with wiring 5 and tests \(ab,ad\). The record with key
\code{4-0-0-6} verifies
\begin{equation}\label{eq:worked}
 \widehat F-\widehat{Y'_{4;abc}}-\widehat{X'_{5;abd}}
             -s\widehat{\Phi(0,5)}
 \ \in\ \Npos[s,h].
\end{equation}
The four degrees before transformation are \(2,2,2,1\).
The last form is the image of \code{cross} under exchange of
\(a,b\). One can reproduce this small example using
\[
 \Phi(i,j)=\sum_{u,v} q^{\eta(u,i)+\eta(v,j)} h_u h_v
 \bigl(X(u\vee i)-X(v\vee j)\bigr)
 \bigl(Y(u\vee i)-Y(v\vee j)\bigr),
\]
where \(X(p),Y(p)\) are the two readings of a partition. For
each \(q^t h_u h_v\) of a form of degree \(d\), distribute its
coefficient to \(s^{t+l}h_u h_v\) with multipliers
\(\binom{d-t}{l}\) for \(0\le l\le d-t\). After like terms
are combined, \eqref{eq:worked} has 155 strictly positive
coefficients and all others zero. The short calculation is
isolated in \code{verify/check\_interfaces.py} under \pkg.

\subsection{Stars and two-centre attachments}\label{sec:aux}
Four comparisons from Peng's star and two-centre calculations
\cite{PengStar,PengDouble} enter both proofs. We give certificates
for them in the notation of \eqref{eq:identity}.

For a single star with all four arms, \eqref{eq:colour} is
\begin{equation}\label{eq:star}
 \mathcal B=\Phi(0,14)+\sum_{i=10}^{13}\Phi(0,i)
                    +\Phi(1,2)+\Phi(3,6)+\Phi(4,5).
\end{equation}
For two new vertices \(u,v\) with the edge \(uv\), let
\(\mathcal B(S,T)\) denote \eqref{eq:colour} when the arms at
\(u\) go to \(S\) and the arms at \(v\) go to \(T\).
Concatenation denotes a subset of marks in these arguments.

\begin{lemma}[Auxiliary comparisons]\label{lem:aux}
The rows \(\mathcal B,\mathcal B(ab,cd),\mathcal B(ab,acd)\)
and \(\mathcal B(ac,bd)\) are nonnegative for every
\(h\in\mathcal H_q\).
\end{lemma}
\begin{proof}
Reconstruct each row from \eqref{eq:colour}. For the star the two
parts have sizes \(0+4\), \(1+3\) or \(2+2\), giving exactly
\eqref{eq:star}. In \code{certificates.json} the key
\code{star} gives \eqref{eq:identity} with 429 terms using only
Section~\ref{sec:algebra}. The other keys are
\code{4-2-1-0-3-12}, \code{4-2-1-0-3-13} and
\code{4-2-1-0-5-10}, with 648, 526 and 295 terms respectively.
Their only additional input is the star row up to relabelling.
Appendix~\ref{app:check} describes the verification of these
identities over the integers.
\end{proof}

\section{A cone for three-terminal networks}\label{sec:cone}
\subsection{The five states}
For a network with ordered terminals \((u,v,o)\), let
\(\lambda_0,\ldots,\lambda_4\) be its actual partition masses
in the order
\begin{equation}\label{eq:five}
            u.v.o,\qquad uv.o,\qquad uo.v,\qquad vo.u,\qquad uvo .
\end{equation}
These local indices are independent of the four-mark indices in
Section~\ref{sec:algebra}. In two copies the local input is the
symmetric array \(v_{ij}=\lambda_i\lambda_j\). We store each
off-diagonal coordinate once, without a factor of two.

For \(\{i,j,k\}=\{1,2,3\}\), set
\[
 W=v_{04},\qquad P_i=v_{jk},\qquad
 D_i=v_{0i}+v_{ii}+qv_{i4}.
\]
Let \(\mathcal C_q\) be the cone of nonnegative symmetric arrays
satisfying, for each \(i\),
\begin{equation}\label{eq:cone}
       W\ge P_j+P_k,\qquad
       D_i\ge \ell W-\ell P_i-P_j-P_k .
\end{equation}
Every network input belongs to \(\mathcal C_q\).
Indeed take as tests the single pairs of states \(j,k\).
The bridge state is \(i\), and the unnormalized covariance is
\((\lambda_0+\lambda_i)\lambda_4-\lambda_j\lambda_k\).
Subtracting the two lower bounds in \eqref{eq:bounds} gives
\(W-P_i-P_k\) and \(W-P_i-P_j\) after multiplication by
the squared total weight. The upper-bound slack gives
\(D_i-\ell W+\ell P_i+P_j+P_k\).
Varying the tests proves \eqref{eq:cone}. The first inequalities
are Liu's three-point comparison
\cite[split-root report, Corollary~2]{Liu}. Both sets of
constraints also occur in Niu~\cite[\S3.3]{NiuII}.
In his notation \(A_0=\lambda_0\), \(H_0=\lambda_4\), and
the \(B_i\) are \(\lambda_1,\lambda_2,\lambda_3\) indexed by
the isolated terminal. His upper bound is
\[
 \ell\bigl(W-P_1-P_2-P_3\bigr)\le D_i+q(P_j+P_k),
\]
which is precisely the second inequality of \eqref{eq:cone}.
Our next step is to generate this outer cone explicitly for
each \(q\). For a related five-state inequality in the forest
model see \cite[Theorem~1.3]{ForestThree}.

\subsection{Generators}
Write \(e_{ij}\) for the symmetric unit array at the unordered
coordinate \(ij\). To \emph{place} an amount \(b\) in \(D_i\)
means to choose one of
\begin{equation}\label{eq:place}
       b e_{0i},\qquad b e_{ii},\qquad (b/q)e_{i4}.
\end{equation}
We write \(E_i(b)\) for a choice from this list. Choices for distinct
\(i\) are independent. Table~\ref{tab:generators} specifies the
arrays by giving their coordinates \(W,P_i\) and any placements.
All unspecified coordinates are zero.

\begin{table}[htb]
\centering
\small
\begin{tabular}{@{}lrl@{}}
\toprule
Family & Count & Nonzero entries or placement rule\\
\midrule
Free & 11 & \(e_{ij}\) except for \(04,23,13,12\)\\
\(\mathsf P_i\) & 3 & \(W=1,\ P_i=1\)\\
\(\mathsf L\) & 1 & \(W=2,\ P_1=P_2=P_3=1\)\\
\(\mathsf U_I\) & 4 & \(W=|I|-q,\ P_i=\ell\) for \(i\in I\), \(\ I\subseteq\{1,2,3\},\ |I|\ge2\)\\
\(\mathsf A_i\) & 9 & \(W=1,\ P_i=\ell\), with \(E_i(q\ell)\)\\
\(\mathsf Z\) & 27 & \(W=q\), with \(E_i(q\ell)\) for all \(i=1,2,3\)\\
\bottomrule
\end{tabular}
\caption{The 55 vectors. In the last two families the third placement
in \eqref{eq:place} puts \(\ell\) in \(v_{i4}\).
All entries are polynomials in \(q\).}
\label{tab:generators}
\end{table}

\begin{prop}\label{prop:55}
For each \(0<q<1\) the 55 arrays of Table~\ref{tab:generators}
generate \(\mathcal C_q\) by nonnegative linear combinations.
They represent distinct extreme rays.
\end{prop}

\begin{proof}
If \(W=0\), the first inequalities of \eqref{eq:cone} force
all \(P_i=0\), leaving just the free coordinates. Otherwise
divide the whole array by \(W\) and continue with \(W=1\).
Put \(p_i=P_i\) in this normalization and \(t=p_1+p_2+p_3\).
The domain and the smallest possible \(D_i\) are
\begin{equation}\label{eq:minimum}
     p_i\ge0,\qquad t-p_i\le1,\qquad
     d_i(p)=\max\{0,\ell-t+qp_i\}.
\end{equation}
The domain is bounded, since \(0\le p_i\le1\).
We first decompose \((p,d_1(p),d_2(p),d_3(p))\) as a convex
combination. On each closed cell obtained by fixing the weak
signs of the three affine expressions, the \(d_i\) are affine.
It suffices to find the vertices of the cells, and we may
subdivide further at \(t=\ell\) and \(t=1\).

\mpar{The two end regions}
For \(t\le\ell\) the expressions are nonnegative, and the
simplex has vertices \(0\) and \(\ell e_i\), with \(e_i\)
now a unit vector of \(\mathbb R^3\).
For \(t\ge1\) all expressions are nonpositive. Every point here
has the representation
\[
 p=\sum_{i=1}^3 \bigl(p_i-(t-1)\bigr)e_i
             +2(t-1)(1/2,1/2,1/2).
\]
The coefficients sum to one and are nonnegative by \(t-p_i\le1\).
On the face \(t=\ell\) the three expressions reduce to \(qp_i\).
On \(t=1\) they reduce to \(q(p_i-1)\).
Consequently the cuts along those faces introduce no further
vertices, even for cells defined using a mixture of weak signs.

\mpar{The open middle region}
If \(\ell<t<1\), then all \(t-p_i\le1\) are strict.
At any vertex of a cell, at least three independent equalities
must hold. Otherwise a short segment in a common null direction
would lie in the cell and contain the point in its relative
interior. The only possibilities are
\[
                       p_i=0
              \quad\text{or}\quad p_i=(t-\ell)/q.
\]
The two cannot occur for the same index. Each index must
therefore supply one equality. If there are \(r\) positive
coordinates, they are all \(\ell/(r-q)\). For \(r=1\) this
gives \(t=1\), so only \(r=2,3\) occur in the open region.

The list now consists of twelve points. The origin needs
\(d_i=\ell\) for every \(i\), and \(\ell e_i\) needs only
\(d_i=q\ell\). At the other points all minima vanish.
After restoring a convenient positive \(W\), these give
\(\mathsf Z,\mathsf A_i,\mathsf P_i,\mathsf L,\mathsf U_I\)
as in the table. Direct substitution shows they satisfy
\eqref{eq:cone}, as do the free coordinates.

\mpar{Lifting the combination}
There remains a distinction between a total \(D_i\) and the
three coordinates that supply it. For \(D_i>0\) define
\[
      \theta_i=\frac{1}{D_i}(v_{0i},v_{ii},qv_{i4}).
\]
For \(D_i=0\) use any probability vector. At each vertex of the
chosen cell, distribute its minimum for \(i\) among the three
placements with proportions \(\theta_i\). This is a convex
combination of the allowed simultaneous placements, using
product weights over \(i\). By affinity the resulting three
coordinates, in units \((v_{0i},v_{ii},qv_{i4})\), are
\(d_i(p)\theta_i\le D_i\theta_i\) coordinatewise. If \(D_i=0\),
every vertex with positive weight in the combination has zero
minimum for \(i\). All unused mass lies in free coordinates.
Adding their unit vectors with the remaining weights and
undoing normalization proves generation.

\mpar{Extremality}
Consider a normalized nonfree vector in the list as a sum of
two cone elements. Terms with \(W=0\) have \(P_i=0\). Normalize
the remaining terms individually to \(W=1\), using their original
\(W\)'s as convex weights. Any homogeneous inequality tight at
the sum is tight in every term, including all zero coordinates.
These equalities fix \(p\) in each normalized term, as follows.
\begin{itemize}
\item At \(0\) all \(p_i\) vanish. At \(e_i\) the two zero coordinates
and one tight pair sum determine the point. At \((1/2,1/2,1/2)\)
all three pair sums are tight.
\item At \(\ell e_i\) the other two coordinates vanish.
For \(j\ne i\) both bounds on \(D_j\) are tight, so
\(0=\ell-t+qp_j=\ell-t\).
\item At \(\mathsf U_I\) the coordinates outside \(I\) vanish.
For every \(i\in I\) both bounds on \(D_i\) are tight,
giving \(qp_i=t-\ell\). Thus \(p_i=\ell/(|I|-q)\) on \(I\).
\end{itemize}
Since each \(D_i\) is already minimal, every normalized term
has this same minimum and no \(W=0\) term can supply any
part of a \(D_i\). The unused coordinates \(00,44\) vanish,
and each positive minimum uses just one of its three coordinates.
Hence each term is proportional to the listed vector.
Every free unit vector is extreme by nonnegativity. The listed
directions are distinct for \(0<q<1\), as seen from their
normalized projections and placements.
\end{proof}

Appendix~\ref{app:cone} gives a second derivation of the generating
set by intersecting triples of boundary planes.

\section{Networks with a common centre}\label{sec:hub}
\subsection{Gluing before forgetting the centre}
The construction of Section~\ref{sec:formalintro} accommodates
any finite family of edge-disjoint networks meeting one another
only at the marks and \(o\), and meeting \(H\) only at the marks.
Suppose each network uses at most one mark of each tested pair.
Assign it to one of the pairs \(ac,cb,bd,da\) containing all its
marks. For each pair, take the union of the assigned networks and
include the two marks and \(o\) as terminals, even if isolated.
An empty group thus consists of three isolated vertices.
We use the partition weights of the \emph{union} within each
group, since its networks may share several vertices.

With \(o\) as the third terminal on each side, we use the
following lists of ordered pairs.
\begin{equation}\label{eq:sides}
        \mathcal S_2=(ac,bd),\quad
        \mathcal S_3=(ac,db,ad),\quad
        \mathcal S_4=(ac,cb,bd,da).
\end{equation}
Each list involves all five vertices. We treat the two-side case
separately and use the three-side case in the proof for four sides.

Let \(n\) be the number of sides. For \(\mathbf i\in\{0,\ldots,4\}^n\),
interpret the states from \eqref{eq:five} on the corresponding
triples. Take the join \(\tau_{\mathbf i}\) of the relations
on the \emph{five} vertices, and put
\[
 \pi_{\mathbf i}=\tau_{\mathbf i}|_{\TT},\qquad
 b_{\mathbf i}=\sum_{g=1}^n(3-\#i_g)-(5-\#\tau_{\mathbf i}).
\]
The rank of a join is at most the sum of the ranks, so
\(b_{\mathbf i}\ge0\). If two sides both connect \(a\) to \(o\),
the repeated identification costs a factor of \(q\), even if
no two old marks become connected. This is why the rank is
taken before \(o\) is forgotten.

Initially there are \(3n\) terminal copies. Forming the five
vertices requires \(3n-5\) identifications, \(b_{\mathbf i}\)
of them redundant. Gluing the result to \(H\) requires four
more, with their redundancies accounted for in \(M_{\pi_{\mathbf i}}\).
Writing \(\lambda^g\) for the five masses of side \(g\) gives
\begin{equation}\label{eq:centre-table}
 D_G=q^{-(3n-1)}\sum_{\mathbf i}
 q^{b_{\mathbf i}}\left(\prod_g\lambda^g_{i_g}\right) M_{\pi_{\mathbf i}} .
\end{equation}
For any symmetric arrays \(v^g\), define
\begin{equation}\label{eq:multi}
 \F_n(v^1,\ldots,v^n)=
 \sum_{\mathbf i,\mathbf j}
 q^{b_{\mathbf i}+b_{\mathbf j}}
 \Phi(\pi_{\mathbf i},\pi_{\mathbf j})\prod_g v^g_{i_g j_g}.
\end{equation}
For graph inputs \(v^g_{ij}=\lambda^g_i\lambda^g_j\), this is
\(2q^{2(3n-1)}\Delta_G\). For any \(h\in\mathcal H_q\),
multilinearity and Proposition~\ref{prop:55} reduce the comparison
to finitely many tuples of generators, with \(q\) and \(h\)
still symbolic.

\mpar{A direction outside the graph cone}
Fix the last three inputs at \(e_{00}\). We show that a
positive semidefinite replacement for \(e_{01}\) in the first
position cannot preserve the value of \(\F_4\) for every
admissible graph base. On the first side, \(a,c\) are connected
precisely in states \(1,4\). Compress its array \(v\) by summing
over the classes \(\{0,2,3\},\{1,4\}\) in each index. The
resulting symmetric matrix has diagonal entries \(A,C\) and
off-diagonal entry \(B\). This compression preserves positive
semidefiniteness, and by \eqref{eq:multi} half of \(\F_4\) is
\[
                 A Q(M_0)+B\Phi(0,3)+C Q(M_3).
\]
For \(e_{01}\) the triple is \((A,B,C)=(0,1,0)\).
First take \(H\) with just the edges \(ad,bc\). Both
determinants vanish, since the tests both fail in \(H\) and
read two independent tree edges after wiring \(ac\). As
\(\Phi(0,3)=Z_H h_9>0\), any replacement must have \(B=1\).

On the path \(a,c,b,d\), both events require \(cb\) and
each requires a different additional edge. The edges of a tree
open independently with probabilities \(z_e/(q+z_e)\), so
\(Q(M_0)>0\).
Since \(Q(M_3)\ge0\) by the common endpoint comparison, matching
the value with \(A,C\ge0\) forces \(A=0\), contradicting
\(AC\ge B^2\). Peng's mixtures \cite{PengTriangles} allow
the replacement to depend on \(H\).

\subsection{Nonnegativity on the generators}\label{sec:tensor}
\begin{lemma}[Tuples of extreme rays]\label{lem:networks}
For each of the lists \eqref{eq:sides}, the form \eqref{eq:multi}
is nonnegative on every ordered tuple from Table~\ref{tab:generators}
for every \(h\in\mathcal H_q\).
\end{lemma}
\begin{proof}
We first certify a set of tuples directly and then use symmetry
and multilinearity to cover the rest. In the expansion
\eqref{eq:multi} each off-diagonal entry \(v_{ij}\) contributes
in both orders. For each nonzero polynomial we divide out the
common power of \(q\) and the positive gcd of the integer
coefficients. Tuples with the same normalized polynomial share a
certificate of the form \eqref{eq:identity}, using the comparisons
of Section~\ref{sec:algebra} and Lemma~\ref{lem:aux}.

\mpar{Symmetries}
Exchanging the first two terminals of a side interchanges states
2 and 3 in \eqref{eq:five}. Write \(\rho\) for the induced
permutation of the generators. A permutation of the four marks
in \(\Dih\) acts on the entire base and on the list of sides.
Reverse a side by \(\rho\) whenever its orientation is reversed
by the permutation. In the two-side case \((a\,b)(c\,d)\)
interchanges the sides. The \(55\cdot56/2=1\,540\) unordered
choices reduce to \(1\,358\) polynomial records, all checked
directly. For three sides \((a\,d)(b\,c)\) sends
\((u,v,w)\) to \((v,u,\rho w)\). For four sides use the
rotations and reflections of the cycle \(a,c,b,d\).
Each reflection reverses all four orientations.

\mpar{An auxiliary coordinate}
Use the eleven free vectors and \(\mathsf P_1,\mathsf P_2,
\mathsf P_3,\mathsf L\), and temporarily include
\(\mathsf W=e_{04}\). Call these sixteen vectors simple.
Since \(\mathsf W\) lies outside \(\mathcal C_q\), each tuple
involving it that enters the argument requires its own justification.
For each placement in Table~\ref{tab:generators} we have
\begin{align}
 \mathsf U_I &=
  \ell\sum_{i\in I}\mathsf P_i+(|I|-1)q\mathsf W ,
   \nonumber\\
 \mathsf A_i &= \ell\mathsf P_i+q\mathsf W+E_i(q\ell),
       \label{eq:expand}\\
 \mathsf Z &= q\mathsf W+\sum_{i=1}^3 E_i(q\ell).
   \nonumber
\end{align}
Each \(E_i(q\ell)\) is a positive multiple of a free unit vector.
Call the tuples obtained by expanding one position its
\emph{children} at that position. By multilinearity the parent
value is a nonnegative linear combination of the child values.

\mpar{The omitted side}
If one of four inputs is \(e_{00}\), that side contributes the
discrete relation in both copies. Its rank contribution is zero.
Deleting it gives \(\F_3\) after an allowed relabelling and
reorientation. For example, deleting \(cb\) leaves \(ac,bd,da\),
so the last two sides are reversed to obtain \(\mathcal S_3\).
This reduction covers all \(55^3\) choices of the other three
inputs once the three-side case is established.

\mpar{Induction on the number of expandable positions}
Start with the directly certified tuples and their symmetry images.
For \(n=4\) add the omitted-side tuples just described. Each expansion of
a position of type \(\mathsf U,\mathsf A,\mathsf Z\) decreases
the number of expandable positions by one. Induction proves
the inequality for a tuple whenever all its children at a
single position have been certified. After at most \(n\) rounds the
enumeration covers all \(55^n\) required tuples.

\begin{table}[htb]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Sides & Required tuples & Direct tuples & Records & Weighted terms & Positive residuals\\
\midrule
2 & \(3\,025\) & \(1\,540\) & \(1\,358\) & \(37\,353\) & \(649\,508\)\\
3 & \(166\,375\) & \(8\,862\) & \(4\,161\) & \(56\,580\) & \(1\,372\,802\)\\
4 & \(9\,150\,625\) & \(6\,943\) & \(1\,837\) & \(13\,950\) & \(603\,719\)\\
\bottomrule
\end{tabular}
\caption{Coverage in Lemma~\ref{lem:networks}. Direct tuples
are counted up to the stated symmetries. For three and four sides
these include auxiliary tuples. Residuals count strictly positive
coefficients after collection in \eqref{eq:identity}.}
\label{tab:sides}
\end{table}

\mpar{Counting the remaining orbits}
For a second enumeration, let \(d\) be the number of expandable
positions and keep only the orbits still to be proved at each
level. At \(d=0\) start with all tuples of simple vectors, omitting
\(e_{00}\) for four sides. This omission is preserved because
\eqref{eq:expand} never introduces \(e_{00}\).

At level \(d>0\), any remaining tuple must have at least one
unproved child at \emph{each} expandable position. We may therefore
generate all candidates by reversing one expansion from level
\(d-1\), then discard the directly certified tuples and those
with all children proved at some position. The reversal \(\rho\)
commutes with expansion as a relation on vectors, so this
enumeration is exhaustive up to symmetry.

For three and four sides the initial counts at level zero are
\(2\,112\) and \(6\,600\) orbits, respectively. After removing
the proved tuples, the counts at successive levels are
\(12,41,3,0\) for three sides and \(2,29,0,0,0\) for four.
Every remaining tuple contains \(\mathsf W\), so all required
tuples are covered. Table~\ref{tab:sides} gives the counts for
the certificates described in Appendix~\ref{app:check}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hub}]
Fix \(h\in\mathcal H_q\) and decompose each input of
\eqref{eq:multi} into extreme rays by Proposition~\ref{prop:55}.
Multilinearity expresses \(\F_4\) as a nonnegative linear
combination of the values in Lemma~\ref{lem:networks}.
The assertion for graph bases follows from Section~\ref{sec:baseclass}.
\end{proof}

For the four unions of networks described at the start of this
section, each array \(\lambda^g(\lambda^g)^{\mathsf T}\) belongs
to \(\mathcal C_q\) by \eqref{eq:bounds}. Equations
\eqref{eq:centre-table} and~\eqref{eq:multi} then yield
\(\Delta_G\ge0\), recovering Peng's graph inequality
\cite{PengTriangles,PengStar}.

\section{Three and four new vertices}\label{sec:small}
We prove Theorem~\ref{thm:small} by deletion and contraction,
keeping all the new activities as variables when at most three
vertices are added. With four new vertices, the proof groups
three adjacent powers of a single arm activity.

\subsection{The finite list of supports}\label{sec:supports}
Use \(m=4\) marks with tests \(ab,cd\) or \(m=3\) marks with
tests \(ab,ac\). In the latter case \eqref{eq:bounds} supplies
the base sign. Call an edge joining a tested pair a \emph{test
edge}. We consider two lists of simple supports \(L\), requiring
degree at least three at each new vertex.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(m=3,4\) and \(0\le k\le3\), allow internal edges, arms
and edges between marks other than test edges.
\item For \(m=k=4\), allow internal edges and arms only.
\end{enumerate}

\Needspace{7\baselineskip}
To use \eqref{eq:colour} for three marks, adjoin an isolated fourth
mark \(d\) to the base and pin \(d\) to \(a\) in each colour, so
that \(cd\) reads \(ca\). The possible base indices are then
\(0,1,3,5,10\). Since \(d\) starts as a singleton in both the base
and the attachment, the pin adds one edge and one unit of rank
in each colour and leaves the redundancy with the base unchanged.
The isolated vertex contributes a common positive factor. We
evaluate the incident comparisons on this enlarged base with
the mass vector restricted to the five indicated indices.

\begin{lemma}[Squarefree coefficients]\label{lem:small}
The coefficient \(F_L\) in \eqref{eq:colour} is nonnegative
for every support in list \textup{(a)} and for every support in
list \textup{(b)} outside the orbit of
\begin{equation}\label{eq:path}
 L_*=\{ru,uv,vs,\; ar,au,av,as,\; br,cs,ds\},
\end{equation}
where \(r,u,v,s\) are the four new vertices.
\end{lemma}

\begin{proof}
We enumerate the supports up to symmetry and apply the
certificate identity of Section~\ref{sec:identity} to one
representative of each required orbit.

Fix a labelled simple graph \(J\) on the \(k\) new vertices.
The admissible subsets of arms at a vertex \(v\) have sizes at
least \(\max(0,3-\deg_J v)\). The available mark-to-mark edges
are \(bc\) in the three-mark case, \(ac,ad,bc,bd\) when
\(m=4,k\le3\), and none for \(k=4\). Denote their
number by \(b_{m,k}\). The total number of labelled supports for \(m,k\) is
\begin{equation}\label{eq:count}
   2^{b_{m,k}}\sum_{J}\prod_{v\in V(J)}
        \sum_{i=\max(0,3-\deg_J v)}^m\binom mi .
\end{equation}
The symmetries are all permutations of the new vertices, together
with \(\Dih\) on four marks or the group generated by exchanging
\(b,c\) on three marks. In the latter case we act on the three
marks before introducing the pin.

One enumeration starts with an internal graph of each isomorphism
type and takes the orbits of arm and mark-edge choices under its
automorphisms and the mark symmetries. The other generates the
full orbit of each supplied representative, verifies admissibility
and distinct orbit minima, and compares the sum of orbit sizes
with \eqref{eq:count}. Table~\ref{tab:orbits} includes the orbit
of \eqref{eq:path}.

\begin{table}[htb]
\centering
\small
\begin{tabular}{@{}crrr@{\hspace{2.1em}}crrr@{}}
\toprule
\(m\)& \(k\)& Labelled & Orbits & \(m\)& \(k\)& Labelled & Orbits\\
\cmidrule(r){1-4}\cmidrule(l){5-8}
3&0&2&2 &4&0&16&6\\
3&1&2&2 &4&1&80&16\\
3&2&34&16 &4&2&\(2\,336\)&221\\
3&3&\(1\,456\)&198 &4&3&\(172\,160\)&\(4\,556\)\\
 & & & &4&4&\(1\,689\,193\)&\(11\,629\)\\
\bottomrule
\end{tabular}
\caption{Reduced supports with all internal labellings.
There are \(1\,865\,279\) supports in \(16\,646\) orbits.
The 96 labelled paths of the exceptional orbit will be grouped.}
\label{tab:orbits}
\end{table}

For each representative other than \(L_*\), we compute
\(F_L\) by \eqref{eq:colour}, using \(Q(M_0)\) for the empty
support. The first file supplies certificates for 622 supports
and a separate copy of the star comparison. The additional files
contain \(16\,024\) support keys, one reserved for the two
comparisons in Section~\ref{sec:path}. For all other keys,
\eqref{eq:identity} holds using the forms of
Section~\ref{sec:algebra} and, up to relabelling, sixteen rows
of the first file (the star, three two-vertex rows and twelve
three-vertex rows).
\end{proof}

\Needspace{10\baselineskip}
\subsection{All coefficients for at most three new vertices}\label{sec:induction}
We prove part~\ref{part:three} of Theorem~\ref{thm:small}
for \(0\le k\le3\) together with its analogue for the tests
\(ab,ac\) on three marks. In both statements we allow loops,
parallel edges and new edges between marks. We induct on the
number of new edges, breaking ties by the number of new vertices.
For the initial case of zero new edges, each new isolate
multiplies the base determinant by \(q^2\).
Related reductions for complementary colourings appear in
\cite{PengSeven,Qian}.

\mpar{Loops and parallel edges}
A loop gives a factor \(1+qx\) in the table. Two parallel
new edges with reduced activities \(x,y\) are equivalent to
one of reduced activity \(x+y+qxy\). In ordinary activities
\(z,z'\) this is \(z+z'+zz'\), including the possibility
that both edges are open. These substitutions preserve
coefficientwise nonnegativity. If one edge belongs to the base,
leave it there and treat the new copy as a labelled edge.
For the general deletion, parallel and series identities see
\cite[\S\S4.3--4.5]{Sokal}.

\mpar{Exponents zero and two}
An exponent zero deletes the edge, while an exponent two
opens it in both copies and hence contracts it in both. These
identities are exact in ordinary activities. At fixed \(q\),
passing to reduced activities and normalized tables scales
each coefficient by a positive factor.

Contracting an edge incident to a new vertex reduces the
number of new vertices and may create an edge between marks.
If two marks coalesce, we take the same quotient of the base.
A constant test makes the determinant zero, and two identical
tests give the product of the success and failure weights, with
nonnegative coefficients. In the remaining case the tests share
an endpoint, so \eqref{eq:bounds} supplies the sign on the
quotient base.

\mpar{The coefficient with all exponents one}
An isolated new vertex disappears from \(T_K\). A degree-one
vertex gives the factor \(1+x\) in \(T_K\) and hence a factor
two in the coefficient with exponent one. For a degree-two
vertex with activities \(x,y\), delete it and its two edges.
Write \(T\) for the resulting normalized table and \(T+tU\)
for the table obtained by joining its neighbours by a new edge
of reduced activity \(t\). The original table is
\[
                    (1+x+y)T+xyU .
\]
In fact the three choices using at most one edge do not change
the other connections, while using both has the nullity and
boundary partition of the extra edge. Thus the coefficient of
\(xy\) in the determinant is
\begin{equation}\label{eq:series}
               2Q(T)+\Phi(T,U).
\end{equation}
The second summand is the coefficient of \(t\) in \(Q(T+tU)\).
Both smaller problems have fewer edges, even if the new edge
duplicates an existing one. The induction hypothesis controls
each remaining coefficient in \eqref{eq:series}.

Finally, \eqref{eq:test} and induction deal with any actual test
edge. The remaining supports belong to list~(a) of
Section~\ref{sec:supports}, so Lemma~\ref{lem:small} proves
part~\ref{part:three}.

\subsection{The exceptional path}\label{sec:path}
For four new vertices take the full simple pattern with all
six internal edges and all sixteen arms. Missing edges can be
assigned activity zero after the coefficient statement in the
internal variables has been proved. Parallel edges and loops
are handled by the preceding positive substitutions.

Consider a monomial in \(Q(T_K)\). An exponent two allows us to
contract the corresponding edge. Since every new edge has a new
endpoint, at most three new vertices remain, and
part~\ref{part:three} applies even if the contraction creates
edges between marks. For a squarefree monomial with support \(L\),
a new vertex of degree at most two in \(L\) likewise reduces the
problem to at most three new vertices by the preceding isolate,
leaf or series calculation. All other supports belong to list~(b)
of Section~\ref{sec:supports}, leaving just the orbit of \(L_*\)
by Lemma~\ref{lem:small}.

\Needspace{17\baselineskip}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.03cm,y=1.04cm]
\coordinate (r) at (-3,0);
\coordinate (u) at (-1,0);
\coordinate (v) at (1,0);
\coordinate (s) at (3,0);
\coordinate (a) at (0,1.62);
\coordinate (b) at (-4.6,.33);
\coordinate (c) at (4.6,.91);
\coordinate (d) at (4.6,-.8);
\foreach \t in {r,u,v,s}{\draw[arm] (a)--(\t);}
\draw[arm] (b)--(r) (d)--(s);
\draw[edge,line width=1.15pt] (r)--(u)--(v)--(s);
\draw[draw=Warm,line width=1.45pt] (s)--node[above=.6pt,sloped,font=\small,text=Warm] {\(x\)} (c);
\foreach \t in {r,u,v,s}{
  \node[site] at (\t) {};
  \node[below=3.5pt,dotlabel] at (\t) {\(\t\)};
}
\foreach \t in {a,b,c,d}{\node[markedsite] at (\t) {\(\t\)};}
\end{tikzpicture}
\caption{The exceptional support \(L_*\) in Lemma~\ref{lem:small}.
The three internal edges form the path \(r-u-v-s\). We vary the
exponent of the arm \(cs\) while the other nine edges occur once.}
\label{fig:path}
\end{figure}

Let \(e=cs\), \(x=x_e\), and \(L^-=L_*\setminus\{e\}\).
Set the activities outside \(L_*\) to zero and extract
\(\prod_{f\in L^-}x_f\). The result is
\begin{equation}\label{eq:abc}
       \left[\prod_{f\in L^-}x_f\right]Q(T_{L_*})
                      =A+Bx+Cx^2 .
\end{equation}
Since \(T_{L_*}\) includes all four new vertices, deletion and
contraction of the arm \(e\) give
\(q^4 T_{L_*}=q^4 T_{L^-}+qx\,q^3 T_{L_*/e}\).
Thus \(T_{L_*}=T_{L^-}+xT_{L_*/e}\), with distinct edge labels
retained under contraction. Extracting the same nine-variable
monomial from the three terms of the determinant gives
\(A=F_{L^-}\), \(B=F_{L_*}\) and, for \(f_*\in L^-\) fixed and
\(\bar R=L^-\setminus R\),
\begin{equation}\label{eq:ccc}
 C=\sum_{\substack{R\subseteq L^-\\ f_*\in R}}
 q^{\nu(R\cup\{e\})+\nu(\bar R\cup\{e\})}
 \Phi(\pi_{R\cup\{e\}},\pi_{\bar R\cup\{e\}}).
\end{equation}
The support \(L^-\) misses \(c\) and hence lies outside the
exceptional orbit, giving \(A\ge0\). Contraction gives \(C\ge0\)
by part~\ref{part:three}. We control the middle coefficient by
combining it with each of its neighbours.

\begin{lemma}[Adjacent coefficient sums]\label{lem:path}
At the common scale of \eqref{eq:abc} one has
\[
                       A+B\ge0,\qquad B+C\ge0 .
\]
\end{lemma}
\begin{proof}
We form the two sums from \eqref{eq:colour} and \eqref{eq:ccc}
at the scale of \eqref{eq:abc}, before cancelling any common
powers of \(q\). The two certificates under the key
\code{4-4-19-0-1-1-3-13} in \code{certificates4\_3.json} verify
\eqref{eq:identity} for these sums using the forms of
Section~\ref{sec:algebra} and the four comparisons of
Lemma~\ref{lem:aux} up to symmetry. They contain 721 and 664
weighted terms and yield \(3\,393\) and \(3\,325\) strictly
positive residual coefficients, respectively.
\end{proof}

For \(A,C\ge0\), taking the infimum of \(A/x+Cx\) over \(x>0\)
shows that \(A+Bx+Cx^2\ge0\) for every \(x>0\) precisely when
\(B\ge-2\sqrt{AC}\). If \(B<0\), Lemma~\ref{lem:path} gives
the stronger bound \(-B\le\min(A,C)\), hence \(B^2\le AC\).
One can also read off nonnegativity for every \(x\ge0\) from
\[
  (1+x)(A+Bx+Cx^2)=A+(A+B)x+(B+C)x^2+Cx^3.
\]

\subsection{Disjointness of the groups}\label{sec:unique}
Niu~\cite[\S7, \emph{Paying for the exceptions}]{NiuI} also
uses adjacent deletion and contraction terms. Here each of the
two neighbouring monomials belongs to a unique group. To see
this, fix a total order on the marks. In a labelled copy of
\(L_*\), the unique mark adjacent to all four new vertices plays
the role of \(a\), and its partner \(b\) identifies the end \(r\).
Both remaining marks meet \(s\). Choose the earlier of them to
play \(c\), which fixes the pivot and respects the pairing.

The three monomials have total degrees 9, 10 and 11. The
degree-nine support still determines \(a,b,r\) and hence the
opposite end \(s\). Joining the unique missing mark to \(s\)
restores the original support. For the degree-eleven monomial,
lowering its unique exponent two to one recovers the support.
Thus the groups are disjoint.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:small}]
Section~\ref{sec:induction} proves part~\ref{part:three}.
For part~\ref{part:four}, the three monomials in each group have
the same internal exponents because the pivot is an arm. Once
the arm activities are fixed, each group contributes a nonnegative
amount to a single internal coefficient. Adding the individually
nonnegative contributions of the remaining monomials proves
part~\ref{part:four}.
\end{proof}

\Needspace{9\baselineskip}
\section{Consequences for the unmarked components}\label{sec:consequences}
We combine Theorem~\ref{thm:small} with Peng's common-centre
case \cite{PengTriangles,PengStar}. A set of vertices in a
component \(U\) of \(G-\TT\) \emph{touches} a mark if some
vertex of the set is adjacent to that mark.

\begin{cor}\label{cor:remove}
Suppose that every component \(U\) of \(G-\TT\) has at most four
vertices or contains a vertex \(o\) such that each component of
\(U-o\) touches at most one vertex of each tested pair.
Then \(\Delta_G\ge0\) at all positive activities and every
\(0<q<1\).
\end{cor}
\begin{proof}
The subgraph induced by the marks has nonnegative determinant
by the \(k=0\) case of Section~\ref{sec:induction} applied to
four isolated vertices. Add the components of \(G-\TT\) one
at a time, using Theorem~\ref{thm:small} for each component of
order at most four. In a larger component \(U\), choose \(o\) as
in the hypothesis. Each component of \(U-o\), together with its
edges to \(o\) and the marks, gives one network in the construction
of Section~\ref{sec:hub}. Taking each direct arm from \(o\) to a
mark as a separate network, we obtain the assertion from the
graph case of Theorem~\ref{thm:hub}.
\end{proof}

Suppose a counterexample of minimum order exists at a fixed \(q\).
Deleting any component \(U\) off the marks gives a smaller graph
with nonnegative determinant. If \(U\) satisfied either condition of
Corollary~\ref{cor:remove}, the corresponding extension would restore
it while preserving nonnegative covariance. Hence \(U\) has at
least five vertices, and for every \(o\in U\) some component of
\(U-o\) touches both \(a,b\) or both \(c,d\). The three-mark extension
\cite[Theorem~3.2]{LanII} further implies that \(U\) touches
all four marks.

A large clique whose vertices are adjacent to every mark satisfies
these necessary conditions. Adding it in pieces of order at most
four would require the later pieces to meet the base at previously
added unmarked vertices. The general conjecture remains open.

\appendix
\section{Comparison with a gate construction}\label{app:gates}
In Niu's construction \cite[Theorems~A and~B,
\S\S3.1--3.4]{NiuII}, each of four new query vertices is joined
to the corresponding terminals of two disjoint four-terminal
graphs. A word in \(\{0,1,2\}^8\) records the exponents of these
eight gate edges in the determinant. The word \(22222222\)
contracts all eight gates in both copies, identifying corresponding
terminals up to a positive normalization for reduced activities.

Theorem~A of \cite{NiuII} requires terminal cliques or a
substitute condition on the two tables. To see the force of
the latter condition \cite[\S3.2]{NiuII}, take four isolated
terminals. All compatibility sums have the same positive value.
The prescribed rescaling multiplies the sum for a single pair
by \(3/5\) and leaves the discrete sum unchanged, so inversion
gives a negative mass for the single pair.

For Theorem~B of \cite{NiuII}, we show directly that \(22222222\)
lies outside the 207 listed orbits. Niu's
separate-sign cone on the \(120\) unordered products of
four-mark states has a list of \(237\) generators. In particular
it contains every coordinate vector on which
\[
                   f(i,j)=(X_i-X_j)(Y_i-Y_j)
\]
vanishes. Using our numbering, take the two coordinates
\((3,0)\) and \((5,2)\). They both have \(f=0\). Under direct
identification, the two relative orders give
\[
 (3\vee5,0\vee2)=(10,2),\qquad
 (3\vee2,0\vee5)=(12,5).
\]
The two values of \(f\) are \(-1\) and \(0\). Each join has
rank equal to the sum of its two input ranks, so all eight gates
merge components in each copy for both orders. The resulting
entry in the matrix for sixteen merges is \(-1\). Thus the word
fails the entry test for \(\mathcal S\) in \cite[\S3.4]{NiuII}.
It is its own parent under the rule there, distinct from all
four additional parents \(11111111\), \(11111112\), \(11111122\)
and \(11121112\).

The two generating sets also concern different spaces. Niu's
\(237\) vectors encode the sign of a four-terminal determinant
on products of fifteen states. Proposition~\ref{prop:55} treats
products of \emph{five} states under six linear constraints.
Theorem~\ref{thm:hub} uses four such three-terminal arrays and
a base vector in \(\mathcal H_q\).

\Needspace{14\baselineskip}
\section{Verification of the certificates}\label{app:check}
\subsection{Reproducing the calculation}
The directory \pkg contains the certificates and two implementations
of the polynomial comparisons and orbit enumerations.
From the directory containing \code{main.tex}, the command
\begin{verbatim}
    python3 -B anc/run.py
\end{verbatim}
verifies all certificates using the Python standard library.
With NumPy installed, the command
\begin{verbatim}
    python3 -B anc/run.py --both
\end{verbatim}
also runs the second implementation. Both scripts reconstruct the
target polynomials and verify the identities over the integers.
The calculation includes checks on the integrity of the data and
on the identities relating partition tables to graph weights.

\subsection{An alternative enumeration of the generators}\label{app:cone}
For an alternative proof of the generation assertion in
Proposition~\ref{prop:55}, normalize to \(W=1\) and put \(q=s/(1+s)\).
In homogeneous coordinates \((W,P_1,P_2,P_3)\) the nine boundary
planes are
\[
  P_i=0,\qquad W-P_j-P_k=0,\qquad
  W-P_i-(1+s)(P_j+P_k)=0,\qquad i=1,2,3,
\]
where \(j,k\) are the other indices. The last three equations
record changes of formula for the minimum in \eqref{eq:minimum}.
Every vertex of a cell comes from three independent active
constraints. For each triple the four signed maximal minors
give homogeneous intersection coordinates. The first coordinate
tests independence in the chart \(W=1\). Its sign fixes the
orientation for the inequality tests.

The signed minors and feasibility slacks are integer polynomials
in \(s\). Each polynomial whose sign is needed either vanishes
identically or has all its nonzero coefficients of the same sign,
so the classification holds for every \(s>0\). Of the 84 triples,
6 are singular in this chart, 30 are infeasible and 48 are feasible.
Cross multiplication identifies twelve distinct projected points.
A point with \(r\) strictly positive minimum requirements admits
\(3^r\) placements in \eqref{eq:place}. The script
\code{verify/check\_cone.py} compares the resulting 44 lifts and
11 free unit vectors with the arrays used in the calculation.

\subsection{Data layout and dependencies}\label{app:format}
The eight JSON files in \code{anc/data/} contain five batches,
as detailed in Table~\ref{tab:totals}. The additional-support
batch is divided into \code{certificates4\_1.json} through
\code{certificates4\_4.json}. Within each batch the following
conventions suffice to reconstruct the calculation.

\mpar{Supports}
A key of the form \code{m-k-t-b-}\(a_1\)\code{-}\(\cdots\)\code{-}\(a_k\)
uses \(m\) marks and \(k\) new vertices.
The marks \(a,b,c,d\) have numbers \(0,1,2,3\), and new
vertices start at 4 even in the three-mark case.
Each \(a_i\) is the arm mask at the corresponding vertex,
with bits \(1,2,4,8\) for \(a,b,c,d\).
The mark-edge mask \(b\) uses the ordered list
\(ac,ad,bc,bd\), or \(bc\) for three marks.
For \(k\le3\), \(t\) is the number of internal edges, taken
from the start of the lexicographic list. This gives one
representative of every internal isomorphism type.
For \(k=4\), \(t\) is a bit mask in the order
\(45,46,47,56,57,67\), starting at the least significant bit.
The eleven representatives used are
\[
                 0,1,3,7,11,15,19,31,33,51,63.
\]
In particular, \(19=1+2+16\) gives \(45,46,57\), and the
order of new vertices for \eqref{eq:path} is \(u,v,r,s\).
The corresponding key gives the two records of
Lemma~\ref{lem:path}, in the order \(A+B,B+C\).

\mpar{Network inputs}
We denote a free coordinate by its two indices and the other
generators by their family letters in Table~\ref{tab:generators}.
The suffix of \code{U} lists the elements of \(I\), that of
\code{A} gives the index \(i\) and one placement digit, and
that of \code{Z} gives three placement digits. The digits
\(0,1,2\) refer to the choices in \eqref{eq:place}, in order.
The name \code{W} denotes the auxiliary vector.

In \code{cross.json} a key consists of \code{R1\_} followed by
the two names separated by an underscore. In the three- and
four-side files, each tuple in \code{cases} ends with a zero-based
index into \code{tables}. Tuples sharing a record must have
identical primitive polynomials.

\mpar{One record}
A record contains an upper bound on the degrees in \(s\)
after multiplication, a list of weighted terms and, optionally,
a list of permutations. The default list consists of the identity.
Each term is \(\bigl[[\text{tag},j,I],c\bigr]\), where \(c\)
is a positive integer, \(j\) a nonnegative integer, and \(I\)
a list of at most two mass indices, empty if omitted.
It multiplies the indicated transformed polynomial by
\(c s^j\prod_{i\in I}h_i\). The tag \code{goal} has positive
sign and all other tags have negative sign. The tags
\code{H}, \code{X}, \code{Y} followed by a wiring number,
a dot and three ordered digits mean \eqref{eq:rows}.
Other row names except \code{base} carry a permutation of
the four marks after a dot. The digits give the images of
\(a,b,c,d\) in that order. A relabelling \(\sigma\) sends
\(h_i\) to \(h_{\sigma(i)}\), with \(\sigma(i)\) the relabelled
partition. For an ordinary support, divide its nonzero polynomial
by \(q^r\), where \(r\) is the least exponent of \(q\) occurring
after collection. Use this same polynomial whenever the support
is later cited as a row. The two path sums are formed at their
original scale. For network targets the primitive normalization
is specified in Section~\ref{sec:tensor}.

The verification of a record reconstructs \(F\) and the
previously established forms \(L_i\), applying the binomial
transformation of Section~\ref{sec:identity} separately to each.
Every listed permutation must belong to \(\Dih\) and fix \(F\).
For three marks only the identity occurs in a record.
After summing the signed multiples over the listed permutations,
we collect terms by the exponent of \(s\) and the multiset of
all mass indices, including the two from the quadratic form.
We verify the degree bound, the occurrence of a positive
\code{goal} term of the form \(c s^j h_0^r\) with \(r\ge0\),
and the nonnegativity of every resulting coefficient.

The standard-library implementation orders the records by
dependency. For the network comparisons it uses the base forms
and the four auxiliary comparisons of Lemma~\ref{lem:aux}.
The NumPy implementation starts with this lemma, proceeds to
the ordinary comparisons of the first batch and then uses the
dependencies specified in Lemmas~\ref{lem:networks}
and~\ref{lem:small}.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Batch & Records & Weighted terms & Positive residuals\\
\midrule
Initial supports and separate star & \(623\) & \(19\,033\)& \(298\,246\)\\
Additional supports and both path sums & \(16\,025\)&\(336\,024\)&\(8\,433\,605\)\\
Two sides & \(1\,358\)&\(37\,353\)&\(649\,508\)\\
Three sides & \(4\,161\)&\(56\,580\)&\(1\,372\,802\)\\
Four sides & \(1\,837\)&\(13\,950\)&\(603\,719\)\\
\midrule
Total & \(24\,004\)&\(462\,940\)&\(11\,357\,880\)\\
\bottomrule
\end{tabular}
\caption{Numbers checked by both implementations. Weighted terms are
counted before summing over listed permutations. The support counts
differ from the orbit counts by the separate star comparison and
the two records in place of one exceptional coefficient.}
\label{tab:totals}
\end{table}

\subsection{Exact arithmetic}\label{app:arith}
For each boundary and interior size the standard-library
implementation labels a component by its least vertex and
tabulates all edge subsets, including the pin for three marks.
The enumeration over all supports and the two neighbours of
the exceptional path gives \(261\,716\,694\) ordered colourings.
For one colour, a state records a contribution of at most
\(14\cdot15\) to the pair index, plus \(225\) times a nullity
of at most 22. Thus each state fits in 16 unsigned bits.
Subsequent counts use Python integers.

The same implementation encodes an initial polynomial
\(\sum_j a_j q^j\) as \(\sum_j a_j 2^{40j}\) and recovers its
coefficients as balanced digits before the transformation to \(s\).
For a fixed colouring the absolute
contribution to any coefficient of \(h_i h_j\) is at most two,
since there are at most two orders. There are at most \(2^{22}\)
colourings, so a coefficient in a support polynomial has
absolute value at most \(2^{23}\), or \(2^{24}\) for a sum of
two neighbours. The elementary rows of Section~\ref{sec:algebra}
have much smaller bounds, directly from their sums of products.
For each vector in Table~\ref{tab:generators}, the sum of absolute
coefficients of its entries, counting both orders, is at most 20.
Thus \(2\cdot20^4\) bounds each coefficient of a four-side target.
These bounds are below \(2^{39}\), so decoding is unique. Factors
of \(q\) common to a polynomial correspond to zero low digits.

The NumPy verifier for the additional supports tabulates
transitions between partitions of at most eight vertices
(\(4\,140\) states). It pairs each subset with its complement
and uses one orientation with \(\Phi\), so each count is at
most \(2^{21}\). State indices fit in 32 bits and accumulations
in signed 64 bits. For the three- and four-side calculations
the \(2\cdot20^4\) bound permits signed 32-bit arithmetic.
In both verifiers the expansion in \(s\) and all certificate
sums use arbitrary-precision integers.

\begin{samepage}
\section*{Computation and use of AI}
We used linear programming to find the multipliers in
\eqref{eq:identity} and verified the resulting certificates by
exact integer arithmetic. OpenAI Codex (GPT-6) helped develop
the coefficient and cone arguments, review the literature and
run the computations. It drafted the manuscript and wrote the
programs for constructing and verifying the certificates.
\end{samepage}


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{.52em plus .1em minus .1em}
\setlength{\parskip}{0pt}

\bibitem{Thomas}
\texttt{0thomas}.
\href{https://github.com/lefttosolve2/open-math-agents/blob/6b7e216c9d265b6ce3ea7f5725f55e6253f9546e/reductions/random-cluster-connectivity-positive-correlation.R2.lean}{Random-cluster connectivity positive correlation, reduction R2}.
Open Math Agents, Lean source, commit \code{6b7e216c}, 24 December 2026.
See \code{piece\_sign} and \code{correlation\_three\_piece}.

\bibitem{Altes}
S.~Altes and R.~Altes, with Perplexity Computer.
\href{https://github.com/SteveAltes/random-cluster-chains/blob/d3daaed8dbe84ec8adc947bfa3af942eca002fc2/paper.md}{Random-cluster connectivity on chains of vertex pairs}.
Working paper v1.0, 16 December 2026, commit \code{d3daaed8}.

\bibitem{AltesB}
S.~Altes and R.~Altes, with Perplexity Computer.
\href{https://github.com/SteveAltes/random-cluster-arbitrary-terminals/blob/6ef91c5a6443a9e7a59a89bff1bcc7eea3cfd64a/paper.md}{Arbitrary terminal pairs in random-cluster trees of four-vertex blocks}.
Working paper v1.0, 16 December 2026, commit \code{6ef91c5a}.

\bibitem{ForestThree}
I.~Kortchemski (contributor, with Astra, Claude and Carbon).
\href{https://hexagonmath.org/abs/2612.02026v1}{Connectivity inequalities and approximate negative correlation in random spanning forests}.
Hexagon 2612.02026v1, 14 December 2026.

\bibitem{BBC}
F.~Bencs, M.~Borb\'enyi and P.~Csikv\'ari.
\emph{Random cluster model on locally tree-like graphs for all non-negative \(q,w\)}.
\href{https://arxiv.org/abs/2612.19358v1}{arXiv:2612.19358v1}, 2026.

\bibitem{Burgos}
J.~M.~Burgos.
\href{https://doi.org/10.1016/j.dam.2017.11.021}{Singularities in Negami's splitting formula for the Tutte polynomial}.
\emph{Discrete Applied Mathematics} \textbf{237} (2018), 65--74.
\href{https://arxiv.org/abs/1605.05499v3}{arXiv:1605.05499v3}.

\bibitem{CR}
R.~A.~\c{C}i\c{c}eksiz and M.~Ravichandran.
\emph{Negative correlations for forests and the \(q<1\) random cluster model}.
\href{https://arxiv.org/abs/2610.00549v1}{arXiv:2610.00549v1}, 2026.
See \href{https://arxiv.org/html/2610.00549v1\#S6}{\S6, Conjecture~6.3}.

\bibitem{LanI}
F.~Lan.
\href{https://zenodo.org/records/25894662/files/polished_01_local_dependence_and_compensation.md?download=1}{Local negative dependence and compensated connectivity in the random-cluster model below one}.
First manuscript in \href{https://doi.org/10.5281/zenodo.25894662}{Zenodo 25894662}, 2 January 2027.

\bibitem{LanII}
F.~Lan.
\href{https://zenodo.org/records/25894662/files/polished_02_irreducible_cores_and_boundary_structure.md?download=1}{Connectivity correlations below one. Irreducible cores, boundary gluing, and forest determinants}.
Second manuscript in \href{https://doi.org/10.5281/zenodo.25894662}{Zenodo 25894662}, 2 January 2027.

\bibitem{Liu}
L.~Liu.
\href{https://doi.org/10.5281/zenodo.25419275}{Random-cluster connectivity correlation for \(0<q<1\)}.
Zenodo 25419275, 19 December 2026. In the collected reports we
refer to the opening chapter on three neighbours and the chapters
on splitting a root, four-arm additions and the extremal sign rule
as the three-neighbour, split-root, four-arm and extremal reports,
respectively.

\bibitem{NiuI}
J.~Niu.
\href{https://github.com/SimonkingCat/random-cluster-forests/tree/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/paper}{Forest representations and four-point inequalities for random-cluster connectivity below one}.
Preprint v2, 20 December 2026, commit \code{7712cd4b}.
See also the sources for
\href{https://github.com/SimonkingCat/random-cluster-forests/blob/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/paper/connectivity.tex}{\S\S7--8}
and
\href{https://github.com/SimonkingCat/random-cluster-forests/blob/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/paper/gains.tex}{\S9}.

\bibitem{NiuII}
J.~Niu.
\href{https://github.com/SimonkingCat/random-cluster-forests/tree/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/four-terminal}{Four-terminal inequalities for random-cluster connectivity below one}.
Preprint v1, 2 January 2027, commit \code{7712cd4b}.
See the
\href{https://github.com/SimonkingCat/random-cluster-forests/blob/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/four-terminal/paper/statements.tex}{theorem statements}
and
\href{https://github.com/SimonkingCat/random-cluster-forests/blob/7712cd4bc5ff153ec6aa3c767709ba9fd3ed02d6/four-terminal/paper/coefficients.tex}{\S3 on the eight gates}.

\bibitem{Pressure}
OpenAI.
\href{https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/Self-dual-random-cluster-interfaces-below-one-September-23-2026/paper.pdf}{Self-dual random-cluster interfaces below one}.
OpenAI Math Release, 23 September 2026.
See the \href{https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/Self-dual-random-cluster-interfaces-below-one-September-23-2026/build/sections/01-pressure.tex}{site-pressure argument}, commit \code{fd4aeeb2}.

\bibitem{PengMargins}
L.~Peng.
\href{https://gist.github.com/Magicalliuning/c77dc85412d5c822276663fd6b92236f/f5e9caa9a6579fbe8bb359368ad387aad8ec221f}{Random-cluster connectivity below one. Two strengthened margins under three-terminal attachments}.
Working note, 12 December 2026.

\bibitem{PengTriangles}
L.~Peng.
\href{https://gist.github.com/Magicalliuning/21d1ca23181e7713661352003a28c203/30c235cd7dc4e5fc1cb8c9f15be5ff7d587ce718}{Random-cluster connectivity below one. Two-triangle decomposition, three-interface reduction and geometry at a negative minimum}.
Working notes, 12 December 2026, revision \code{30c235cd}.
See the note on three interfaces, \S\S2, 4 and 5, especially
Theorem~C and the common-centre example (in Chinese).

\bibitem{PengNotes}
L.~Peng.
\href{https://gist.github.com/Magicalliuning/c12c3b565f21afadcfde3eff1653a08a/37319411fafac65d856d039c5034cbd7206c21cc}{Random-cluster connectivity. Three-terminal gluing, disjoint nonempty groups and probe inequalities}.
Working notes, 15 December 2026. See \code{Note14.md}, \S1
(in Chinese).

\bibitem{PengStar}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/tree/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/four-arm}{An integer certificate for the four-arm coefficient, \(0<q<1\)}.
Proof notes and Lean sources, December 2026, commit \code{02aa5380}.
See \href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/blob/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/four-arm/HubExtension.lean}{\code{four\_star}}.

\bibitem{PengDouble}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/tree/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/dumbbell}{HubDumbbell. Unconditional 2-vertex unmarked extension, six-vertex correlation, and \mbox{UltraDumbbellCore} reduction}.
Lean sources, December 2026, commit \code{02aa5380}.
See \href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/blob/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/dumbbell/HubDumbbellExt.lean}{\code{dumbbell\_extension} and \code{dumbbell\_between}}.

\bibitem{PengSeven}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/tree/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/seven-vertex}{Seven-vertex random-cluster connection inequality in Lean}.
Proof notes and Lean sources, December 2026, commit \code{02aa5380}.
See \href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/blob/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/seven-vertex/HubSevenLists.lean}{\code{C\_list\_allowed\_nonneg}}
and \href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/blob/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/seven-vertex/HubSevenLift.lean}{\code{up\_to\_three} and \code{four\_thin}}.

\bibitem{PengSP}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/blob/02aa5380a5ca717afd1e4f17a73be3462c7868b3/README.md}{All-coefficient positive association of the random-cluster model on series-parallel multigraphs}.
Research repository, December 2026, commit \code{02aa5380}.

\bibitem{PengShort}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/tree/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/three-contact-classes}{Two unrestricted-order classes and an eight-vertex test}.
Proof notes and Lean sources, December 2026, commit \code{02aa5380}.

\bibitem{PengBarrier}
L.~Peng.
\href{https://github.com/Magicalliuning/random-cluster-series-parallel-positivity/tree/02aa5380a5ca717afd1e4f17a73be3462c7868b3/increments/rc/eligible-barrier}{Exact 4-terminal parallel gluing and sharp Eligible barrier}.
Lean sources, December 2026, commit \code{02aa5380}.

\bibitem{Qian}
Q.~Qian.
\href{https://github.com/QingyunQian/OpenProblemHunter/blob/48e75df17c2499f63a829d6d89e3be473412a735/problems/statistical/PC-091535-random-cluster-block-certificate/submission/solution.md}{Strict pair correlation through rank seven or nullity five, with an exact block criterion}.
Physics Commons PC-91535,
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/15564}{contribution 15564}, 31 December 2026, commit \code{48e75df1}.

\bibitem{SchubrOne}
S.~Schubr.
\href{https://doi.org/10.5281/zenodo.25314800}{Connection events in weighted random forests and a conjecture of \probname}.
Luminary Research Archive, edition~1, December 2026.

\bibitem{SchubrFive}
S.~Schubr.
\href{https://doi.org/10.5281/zenodo.25645273}{Connection events in weighted random forests and a conjecture of \probname. Vertex covers of at most five vertices, any marks}.
Luminary Research Archive, edition~5, December 2026.

\bibitem{Sokal}
A.~D.~Sokal.
\href{https://doi.org/10.1017/CBO9780511734885.009}{The multivariate Tutte polynomial (alias Potts model) for graphs and matroids}.
In \emph{Surveys in Combinatorics 2005}, 173--226,
Cambridge University Press, 2005.
\href{https://arxiv.org/abs/math/0503607}{arXiv:math/0503607}.

\bibitem{TitovSep}
D.~Titov.
\href{https://github.com/DTitovAI/physics-commons-research/blob/1f6efb0a2168e239a2faa13123a40216ba8a8339/problem-63-separators/proof.md}{A variance identity for disjoint edges in unrooted random forests}.
Physics Commons, Problem 63,
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/1032}{contribution 1032}, December 2026, commit \code{1f6efb0a}.

\bibitem{Titov}
D.~Titov.
\href{https://github.com/DTitovAI/physics-commons-research/blob/12ef77969f63ace277d4323d47e055dba0e76ab7/pc-90514-four-terminal/proof.md}{Four marked vertices in a weighted random forest with arbitrarily many components attached to all four}.
Physics Commons PC-90514,
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/4507}{contribution 4507}, 21 December 2026, commit \code{12ef7796}.
\end{thebibliography}
\endgroup
\end{document}